\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,xurl}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\sect}[1]{\section{#1}}
\newcommand{\bb}{\overline{B}^{\,4}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\inr}{\operatorname{int}}
\newcommand{\Par}{\operatorname{Par}}
\newcommand{\wv}{\mathtt{0000111011}}
\newcommand{\ww}{\mathtt{1100100001}}
\newcommand{\bvec}{(21211,10789,5487,2791,1421)}
\newcommand{\lname}[1]{\nolinkurl{#1}}

\hypersetup{pdftitle={The Pentanacci Rauzy Tile Is Not a Closed Four-Ball},pdfauthor={Chunqing Liu and Chuyu Liu}}
\title{The Pentanacci Rauzy Tile Is Not a Closed Four-Ball}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We exhibit a point of the original central Rauzy tile of the classical
Pentanacci substitution at which the interior splits locally into
two separated parts. We determine all infinite addresses of the point
using a finite exact certificate. Invariance of domain then rules out
a closed four-ball neighborhood and, in particular, a homeomorphism
between the whole tile and a closed four-ball. The address calculation
and topological obstruction are formalized in Lean~4.36.0.
\end{abstract}
\noindent\textbf{Keywords:} Rauzy fractals, Pentanacci substitution, local
separation, address graph.\\[2pt]
\textbf{MSC2020:} 28A80 (primary); 37B10, 57K40 (secondary).

\section*{Introduction}
The central Rauzy tile of the classical Tetranacci substitution is
homeomorphic to a closed three-ball~\cite{LiuLiuTetranacci}.
The classical Pentanacci tile behaves differently: at one explicit
point, two parts of the interior accumulate but cannot be joined
through the interior in any sufficiently small neighborhood. The key is
to rule out \emph{all other addresses} of the point; finding two addresses
alone would not establish the obstruction. The Tetranacci result is a
point of comparison, not an input to the proof below. We do not classify
the topology of the boundary or of Rauzy tiles of arbitrary five-letter
substitutions.

\sect{The point and its addresses}
For the central-tile construction, see~\cite{Rauzy,ST}. Here $\sigma$ is the substitution
\[
 1\mapsto12,\quad 2\mapsto13,\quad 3\mapsto14,\quad 4\mapsto15,\quad 5\mapsto1 .
\]
Set $u=\lim_m\sigma^m(1)$, and use $\Par$ for the vector of letter counts of a finite word. Put $\sum_{i=1}^5\rho^i=1$ with $1/2<\rho<1$, $\beta=1/\rho$, $r=(\rho,\ldots,\rho^5)$, $E=\{c:\sum_i c_i=0\}\subset\R^5$, and $Pc=c-(\sum_i c_i)r$. The tile and witness are
\begin{equation}\label{K}
 K=\overline{\{P\Par(u_{<n}):n\ge0\}},\quad
 b=\bvec,\quad x=Pb/2 .
\end{equation}

\begin{theorem}\label{thm:main}
The point \(x\) of \eqref{K} lies in \(\partial K\). There is an ambient
open neighborhood \(N\) of \(x\) in \(E\) such that, for every ambient
open \(U\) with \(x\in U\subseteq N\), the set \(U\cap\inr K\) is
disconnected. No subset of \(K\) containing a relative neighborhood of
\(x\) in \(K\) is homeomorphic to the closed unit ball
\(\bb\subset\R^4\). In particular, \(K\) is not homeomorphic to \(\bb\).
\end{theorem}

Write $Mc=(\sum_i c_i,c_1,\ldots,c_4)$, $HP=PM$, and $v=Pe_1$ for the first basis vector $e_1$. The eigenvalue $\beta$ is dominant; the other roots of $f_0(t)=t^5-t^4-\cdots-t-1$ lie strictly inside the unit circle. Indeed \((t-1)f_0(t)=t^5(t-2)+1\). On \(|t|=R\) with \(R>1\) sufficiently close to \(1\), \(R^5(2-R)>1\), so Rouch\'e's theorem puts five roots of the product inside the circle. As \(R\downarrow1\), the only possible root on \(|t|=1\) is \(t=1\), since a root on that circle would satisfy \(|t-2|=1\). As \(f_0(1)\ne0\), the other four roots of \(f_0\) are strictly inside the unit circle. Thus $H$ is invertible and its powers decay exponentially. Write $\ell_i=\sum_{j=1}^{6-i}\rho^j$, so $\ell M=\beta\ell$ and $\ell e_1=1$.

A legal stream $a$ has no five consecutive ones; its address value is $\pi(a)=\sum_{j\ge0}a_jH^jv$. A word $w$ of $h$ digits defines the compact cylinder $K_w=\{\pi(a):a\text{ legal},\ a_{<h}=w\}$. Indeed the first and second positions in an image word contribute $0$ and $e_1$ to the next prefix count $Mc$; the first resets the letter to $1$, and the second changes $i<5$ to $i+1$. Starting at $1$ and reading from the top to the bottom of $\sigma^m(1)$ therefore realizes precisely the finite legal addresses (with $a_0$ the bottom digit). Compactness of the stream space, padding with zeros and uniform convergence give $K=\{\pi(a):a\text{ legal}\}$.

For a legal $a$, start at $Z_0=b$ and set $Z_{t+1}=M^{-1}(Z_t-2a_te_1)$. The orbit is integral since $M$ is unimodular. It is bounded if and only if $\pi(a)=x$: the error after $t$ digits is $H^tPZ_t/2$. In the converse direction $PZ_t$ equals twice the address of the remaining tail, and $\ell Z_{t+1}=\rho(\ell Z_t-2a_t)$ bounds the remaining coordinate.

Writing $Z_t=(z_t,\ldots,z_{t+4})$ and $D$ for forward shift, one has $fz=2a$ for $f=1-D-D^2-D^3-D^4-D^5$. Multiply by $q=-1-D-2D^2-4D^3+6D^4$:
\[
 qf=-1+14D^4+2D^5+D^6-2D^8-6D^9,\qquad -16\le (qfz)_t\le12 .
\]
For a bounded orbit let $B_t=\max_{j\ge t}|z_j|$. At an index $j\ge t+4$ attaining $B_{t+4}$, the identity gives $14B_{t+4}\le16+B_t+11B_{t+4}$. If $B_0>21211$, then $B_4=B_0$, contradicting this inequality. Iterating $B_{t+4}\le\lfloor(16+B_t)/3\rfloor$ nine times gives $B_{36}\le9$.

For a row $g$ and $k\ge36$, put $c_j=gM^je_1$. Expanding $Z_t$ forward $k$ steps gives the bounds below; use the four tests in the table.
\[
 2\sum_{j<k}\min(c_j,0)-9\|gM^k\|_1
 \le gZ_t\le
 2\sum_{j<k}\max(c_j,0)+9\|gM^k\|_1 .
\]
\begin{center}\begin{tabular}{@{}lcc@{}}
\toprule
$g$ & $k$ & Required interval for\ $gZ_t$\\
\midrule
$(-843,1226,436,441,725)$ & $36$ & $[-2973,1981]$\\
$(81,-135,-133,34,263)$ & $37$ & $[-882,828]$\\
$(107,49,-338,-167,-336)$ & $37$ & $[-765,1107]$\\
$(-111,102,-17,770,-565)$ & $40$ & $[-1953,1865]$\\
\bottomrule
\end{tabular}\end{center}
Starting with $(b,0)$, enumerate reachable pairs $(Z_t,r_t)$ where $r_t$ counts terminal ones. Try both digits using the displayed recurrence, discarding five consecutive ones and any state failing a row test. Merge equal pairs; repeatedly remove states with no remaining successor. The provided integer replay gives $40$ reachable states, of which $37$ remain. Only the initial state has two choices, and it is never revisited. Its two paths read
\begin{equation}\label{addresses}
 \mathtt{00001110111000110}(\mathtt{01100})^\omega,\qquad
 \mathtt{1100100001011110}(\mathtt{11000})^\omega .
\end{equation}
Every bounded legal orbit survives all tests; every infinite path in the finite graph is legal and bounded, hence gives a genuine address of $x$. Thus~\eqref{addresses} is exhaustive, not a search to a fixed depth.

\sect{Short chains at interior points}
In the integer strip $\Lambda=\{z\in\Z^5:0\le\ell z<1\}$ define the parent $p(z)=Mz-\lfloor\beta\ell z\rfloor e_1$ and inverse steps $F_d(z)=M^{-1}(z+de_1)$, $d=0,1$. After a zero, height is $<\rho$; at most four ones then keep height $<1$, whereas five ones from any nonnegative height force height $\ge1$. Thus strip paths from zero give precisely the legal streams. For $z\in\Lambda$ let $T_z$ be $Pz$ plus the values of all inverse paths staying in $\Lambda$. The path condition is closed in the digit space (a finite-prefix test at each depth), so $T_z$ is compact. Its paths cannot have five ones and the zero path is allowed. Hence
\[
 Pz\in T_z\subset Pz+K,\qquad T_0=K,\qquad H^mT_z\subseteq T_{p^m(z)} .
\]
The last inclusion prepends the $m$ parent digits. If $c(w)$ is the endpoint obtained from $0$ by reading $w$ using the $F_d$, then $K_w=H^hT_{c(w)}$ for $|w|=h$, by appending admissible tails.

\emph{The strip tiles.} They are locally finite since bounded $Pz$ and bounded $\ell z$ bound $z$. The set $P\Lambda$ is relatively dense: lift a point of $E$ to $\ker\ell$, round coordinates $2,\ldots,5$, and choose coordinate $1$ by the strip condition. This changes the lift by a uniformly bounded amount, as $\ell_1=1$. Approximate $H^{-m}y$ by $Pz_m$ with this uniform error. Now $H^mPz_m\to y$ and belongs to $T_{p^m(z_m)}$, so closedness and local finiteness give a cover of $E$. Baire's theorem and $T_z\subset Pz+K$ give $\inr K\ne\varnothing$. Every nonempty $K_w$ is the closure of its interior: refine a given address, append a zero, and freely continue. The resulting affine copies of $K$ shrink to the given point.

Every parent orbit reaches $0$. Along it $Pp(z)=HPz-dv$ is bounded and hence the orbit is finite. For $s=\sum_i c_i$, $u=c_1$, and $J(c)=\sum_i c_i^2-s^2$, one has $J(F_dc)-J(c)=2(u-s)(u-s+d)\ge0$. Once $J$ stabilizes, $s$ is $u$ or $u+d$ while the child's sum is $u+d$. The child sum is therefore either the parent sum or the parent sum plus \(d\). Along the bounded forward parent orbit the integer sums eventually stabilize at an integer \(L\). Then the first coordinate lies in $\{L-1,L\}$, and after four steps so do all coordinates, by the shift in $M$. If $L\le0$, nonnegative height forces zero. If $L\ge1$, height $<1$ and nonnegative coordinates force the first coordinate to be zero at every subsequent step, so the shift forces all coordinates to be zero.

The first-zero pieces are translates of $H^jK$ ($1\le j\le5$), with volume factors $\rho,\ldots,\rho^5$ with sum $1$, since $|\det H|=\rho$. Hence their pairwise intersections are null. Distinct equal-depth cylinders are likewise null in intersection: remove their common complete blocks $1^j0$ and then use the differing next blocks, completing a terminal run in finitely many ways if necessary. For large \(m\), each \(z\) reaches \(0\) in \(m\) parent steps (zeros extend any shorter parent path). Reversing the parent digits gives a depth-\(m\) path from \(0\) with inverse endpoint \(z\), and prefixing its digits gives \(H^mT_z\) equal to the corresponding cylinder. Distinct endpoints give distinct cylinders. Since each cylinder is the closure of its interior, this proves $T_z\cap\inr T_{z'}=\varnothing$ for $z\ne z'$.

\emph{The short-step criterion.} Put $\nu(c)=\sum_i(c_i)_+-s_+$ for $s=\sum_i c_i$, where $t_+=\max(t,0)$. A strip step is short if its difference has $\nu\le1$. Passing to parents preserves shortness: for the parent difference $c$ with first coordinate $u$, the child difference is $F_\delta c$ with $\delta=0,\pm1$, and
\begin{equation}\label{short}
 \nu(F_\delta c)-\nu(c)
 =(2u-s+\delta)_+ +s_+-u_+-(u+\delta)_+\ge0 .
\end{equation}
The two pairs have equal sums, and the integer pair $(u,u+\delta)$ minimizes the sum of positive parts because its entries differ by at most one.

Suppose two depth-$h$ cylinders contain an interior point $y$ of $K$. Follow their addresses of $y$ to depth $h+m$. Between the two endpoints round the last four coordinates along their straight segment, changing one coordinate per step, and lift the walk to $\Lambda$ by the strip condition. Each step is short: changing one of the last four coordinates by a unit changes coordinate $1$ by at most one since $0<\ell_i<1$ for $i>1$. The walk stays uniformly close to the segment in all coordinates (its height and the segment's height both lie in $[0,1)$). Therefore its images under $H^{h+m}P$ converge uniformly to $y$. Each image lies in the depth-$h$ strip tile of its $m$-th ancestor. At the fixed depth \(h\), the scaled strip tiles are closed and locally finite. A sufficiently small neighborhood of \(y\) thus meets only tiles that contain \(y\). The uniform convergence of the projected walk to \(y\) shows that, for large \(m\), all the visited ancestor tiles contain \(y\). Their zero-level ancestors are $0$ because $y\in\inr T_0$ and the other strip tiles miss $\inr T_0$. Thus these are actual cylinders, and~\eqref{short} makes their successive steps short. This gives a short-step chain of depth-$h$ cylinders, each containing $y$.

\sect{The local obstruction}
By~\eqref{addresses}, only $A=K_{\wv}$ and $B=K_{\ww}$ at depth ten contain $x$. Iterating $F_d$ gives
\begin{equation}\label{cut}
 c(\wv)-c(\ww)=(-1,1,1,0,-1),\qquad \nu(-1,1,1,0,-1)=2 .
\end{equation}
Take an open $N\ni x$ avoiding all other depth-ten cylinders. A point of $A\cap B\cap N\cap\inr K$ would require a short step between the only two possible cylinders, contrary to~\eqref{cut}. Thus $x\in\partial K$. Both interiors accumulate at $x$, by the closure-of-interior property. For every open $U$ with $x\in U\subseteq N$, intersecting $U\cap\inr K$ with $A$ and $B$ gives a disjoint cover by two nonempty relatively closed sets.

If $e:\bb\to S\subseteq K$ were a homeomorphism and $S$ contained a relative neighborhood of $x$, take a small open ball $D$ about $e^{-1}(x)$ with $e(D\cap\bb)\subseteq N$. The image of the convex set $D\cap\inr\bb$ is connected and open in $E$ by invariance of domain~\cite{Brouwer}; it thus lies in $N\cap\inr K$. Its closure contains $e(D\cap\bb)$, which contains a relative neighborhood of $x$ in $K$. Since $\inr A$ and $\inr B$ are open and both accumulate at $x$, the image meets both sides, a contradiction.

\section{Formal verification and reproducibility}
The fixed Lean~4.36.0 project treats the original fixed-word tile,
not an approximation. At order five the project uses
\mbox{\texttt{RauzyNonball.standardFixedTile 5}}.
In the namespace \lname{RauzyNonball.Pentanacci}, the statements used in
the note correspond to the following declarations.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Assertion & Lean declaration\\
\midrule
Exactly two legal addresses & \lname{exactly_two_addresses}\\
Depth-ten carry and short-step value & \lname{carry_vector}, \lname{cut_value}\\
Witness on the frontier & \lname{witness_mem_frontier}\\
Disconnected local interior & \lname{locally_disconnected_interior}\\
No closed four-ball neighborhood & \lname{pentanacci_no_ball_neighborhood}\\
Whole tile not a closed four-ball & \lname{pentanacci_not_closed_four_ball}\\
\bottomrule
\end{tabular}
\end{center}
The short-chain result is \lname{RauzyNonball.Geometry.original_incidenceWalk}.
The fixed verifier includes checks on the axiom dependencies of the final declarations. The exact-arithmetic replay enumerates
the finite graph and verifies \eqref{cut}; it does not prove the geometry
or topology on its own. See the
\href{https://github.com/smilexiaoyu/LiuLiuMath-Research/tree/d40cf00f27ae9ac300891d3858efe9542f906cf1/works/pentanacci-rauzy-nonball/verification}{fixed Lean sources, dependency pins, and replay instructions}.

\noindent\textbf{AI assistance.}
AI tools assisted in preparing and checking the manuscript; OpenAI's
ChatGPT assisted with editing and consistency checks for this version.

\end{document}